\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{graphicx,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{163858}
\definecolor{sea}{HTML}{00665F}
\definecolor{ocher}{HTML}{A54B14}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered=true,pdfauthor={Mingchang Liu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Mingchang Liu}
\date{}

\title{When quantum networks beat\\ Euclidean Steiner length}
\hypersetup{pdftitle={When quantum networks beat Euclidean Steiner length}}
\begin{document}
\maketitle
\begin{abstract}
Three terminals want a shared secret bit or a Greenberger--Horne--Zeilinger
(GHZ) state. They may place helpers anywhere in Euclidean space.
A private bit or a Bell pair on a link costs its length.
The optimal classical cost per bit is the Steiner length.
The quantum cost is strictly smaller precisely when the largest
angle of the triangle is below a critical angle of approximately
\(132.727878^\circ\). A single curve determines this angle, gives a
finite network achieving a saving and yields a lower bound for all
networks. As the angle approaches the threshold from below,
the number of helpers needed for a saving at perfect fidelity
tends to infinity.
\end{abstract}

\section{Introduction}

Put three laboratories at \(T_0,T_1,T_2\). A helper at \(z\) can
prepare a three-party GHZ state and teleport one qubit to each
laboratory. The three Bell pairs used in teleportation cost
\[
       |z-T_0|+|z-T_1|+|z-T_2|.
\]
The minimum over \(z\) is the Steiner length \(S\) of the triangle.
A classical helper at the same point can use three private bits to
send a common secret bit to the laboratories. Can a network of
helpers lower either price?

If the largest angle \(\theta\) is at least \(120^\circ\), a
minimizing helper coincides with a terminal. Even then there is
a range of angles for which a quantum network improves on the two
straight links. The endpoint of this range depends on the angle
alone, however unequal the two adjacent sides are.

\subsection{Model and theorem}
Fix three distinct points in a Euclidean space of dimension at
least two. In the collinear case take \(\theta=\pi\).
We may add any finite number of trusted laboratories and join
any pairs of laboratories. For an edge \(e\) of length \(l_e\)
let \(D_e\) be the size of an independent uniform secret alphabet
shared by its ends in the classical model, or the Schmidt rank
of a shared maximally entangled state in the quantum model.
No other shared resources are available. Local operations and
public classical communication (LOCC) are free. All logarithms measuring
information are to base two. The total cost is
\[
                     \sum_e l_e\log_2 D_e.
\]
At the three terminals the classical target is a common uniform
\(n\)-bit string independent of the public transcript. For outputs \(K_0,K_1,K_2\) and transcript \(M\), we require
\[
 \|P_{K_0K_1K_2M}-P_{(U_n,U_n,U_n)}\otimes P_M\|_{\rm TV}\to0,
\]
where \(U_n\) is a uniform \(n\)-bit string.
The quantum target is the pure state
\[
             2^{-n/2}\sum_{i=1}^{2^n}|i,i,i\rangle .
\]
We require squared fidelity tending to one, averaged over all
outcomes. Denote the infima of the limiting upper costs per bit by
\(C_{\rm cl}\) and \(C_{\rm q}\), respectively. The graph, dimensions and locations
can change with \(n\). We use finite protocols. The bounds also hold
for their limits when the joint classical laws converge in total
variation or the quantum outputs converge in trace norm at each
fixed block length and fixed resource supply.

\begin{theorem}\label{thm:angle}
For three distinct terminals with Steiner length \(S\) and
largest angle \(\theta\), the classical secret bit cost satisfies
\(C_{\rm cl}=S\). There is an angle \(\theta_*\) strictly between
\(120^\circ\) and \(180^\circ\) such that
\[
       C_{\rm q}<S\quad\text{if }\theta<\theta_*,
       \qquad C_{\rm q}=S\quad\text{if }\theta\ge\theta_*.
\]
Below the threshold a finite network produces
the target exactly and deterministically at a cost below \(S\)
per bit. We have \(\theta_*=\pi-2\delta_*\), where \(\delta_*\) is the
value in \eqref{eq:shoot-angle} at the unique root in \((-1,1)\)
of \eqref{eq:shoot}. The computer-assisted enclosure in
Appendix~\ref{app:num} gives
\[
     132.72787800^\circ<\theta_*<132.72787802^\circ .
\]
\end{theorem}

Below the threshold each triangle admits an exact improvement
with finitely many helpers. No fixed number suffices all the way
to the threshold.

\begin{corollary}\label{cor:bounded}
For every integer \(k\ge0\) there exists \(\eta_k>0\) such that
whenever \(\theta_*-\eta_k<\theta\le\theta_*\), every quantum
network with at most \(k\) helpers producing the \(n\)-bit target
with squared fidelity \(F_n>0\) satisfies
\[
           \sum_e l_e\log_2 D_e \ \ge\ S(n+\log_2 F_n).
\]
The same \(\eta_k\) works for all positive lengths of the two
sides adjacent to the largest angle.
\end{corollary}

An exact protocol in this interval costs at least \(S\) per bit.
For a reliable sequence the same lower bound holds in the limit.
Section~\ref{sec:bounded} proves the corollary.

We do not determine the optimal cost below the threshold.
Nilsson \cite[Theorem~8 and (15)]{Nilsson} showed that Bell pairs
can outperform private bits on fixed networks. Here the classical
network may change all its links and helper locations in response
to the quantum construction. Both sides of the comparison therefore
require geometric arguments. Free placement of relays and the
length-times-capacity cost also occur in space information flow
\cite{Space}. The classical task here starts with independent
secret edge keys and requires secrecy from a public listener.
Ordinary multicast need not satisfy this condition.

\subsection{Where the angle comes from}
Put \(T_2=0\) at the largest angle and write \(T_i=d_i u_i\),
where \(d_i>0\) and \(|u_i|=1\) for \(i=0,1\).
Start all helpers at the origin. Moving a helper in direction \(v\)
changes the length of its link to \(T_i\) at rate \(-u_i\cdot v\).
The distances \(d_i\) have disappeared. Moving the ends of a link
between helpers in directions \(v,w\) costs \(|v-w|\) to first order.

We will use triangular arrays of helpers. The displacement assigned
to the \(r\)-th row samples a curve divided by \(r\). The savings on
the two outer links and the costs within the array then grow with the
same harmonic sum. At the critical angle these two terms balance.
The three tangent directions that express this balance will also
give a vector flow on \emph{every} candidate network. Its value equals
the cost of the two straight links. This second use of the curve
explains why optimizing one family of arrays finds the threshold for
arbitrary networks.

\section{The classical cost and two reductions}\label{sec:classical}

A star at a minimizer of \(\sum_i |z-T_i|\) attains \(S\) in
both models. In the classical case the helper masks three copies of
a fresh random string with independent edge keys. In the quantum
case use teleportation \cite{Tele}. At a coincident site no link
is needed.

\subsection{A bound uniform in the number of helpers}

Assign each vertex \(v\) a probability vector \(p_v\) on
\(\{0,1,2\}\), giving terminal \(T_i\) the unit vector \(e_i\).
This is the simplex relaxation of
C\u{a}linescu, Karloff and Rabani \cite{CKR}.
The fractional cut inequality of \cite[Theorem~8]{Nilsson} gives
\begin{equation}\label{eq:frac}
       \sum_{vw}(\log_2 D_{vw})\,\|p_v-p_w\|_{\rm TV}\ge 2n-o(n).
\end{equation}
We include the finite-error argument to make the uniformity clear.
For each \(i\), form the sets \(U=\{v:p_v(i)\ge t\}\) for
\(0<t<1\), with weights \(w_U\) equal to the lengths of the
corresponding intervals of \(t\), adding weights when needed.
Each set contains exactly one terminal, each vertex has covering
weight one, and the weights sum to three.

Let \(X_v\) contain the initially available data and local random
coins at \(v\). We may take the coins finite by approximation.
For public transcript \(M\), consider
\[
             \sum_U w_U H(X_U\mid M)-H(X_V\mid M).
\]
Initially the coins cancel, and an edge variable is counted with
net weight \(\sum_i\max\{p_v(i),p_w(i)\}-1=\|p_v-p_w\|_{\rm TV}\).
A public message decreases the expression or leaves it unchanged.
Indeed, condition on the preceding transcript. All sets containing
the speaker lose the full entropy of the message, with total
weight one, and the final term offsets exactly that loss.

Let \(Z\) be the first terminal's output. At the end
\(H(Z\mid M)\ge n-o(n)\) by secrecy and uniformity, and
\(H(Z\mid X_U,M)=o(n)\) uniformly by agreement and Fano's
inequality. Expanding each entropy by adjoining \(Z\) leaves
at least \(2H(Z\mid M)-o(n)\), since
\(\sum_Uw_U H(X_U\mid Z,M)\ge H(X_V\mid Z,M)\)
by the chain rule in any vertex order. The error depends only
on \(n\) and the target error since the weights sum to three.
This proves \eqref{eq:frac}.

\subsection{Extending and contracting a triangle}

For an equilateral triangle of circumradius \(r\), project all sites
onto the closed triangle and use barycentric coordinates in
\eqref{eq:frac}. For probability vectors of length three, total
variation equals the maximum absolute coordinate difference.
Each coordinate has gradient of length \(2/(3r)\), the reciprocal
of the altitude. Projection is nonexpansive, so the cost is at
least \(3rn-o(n)\).

If all angles are below \(120^\circ\), a minimizing star has
center \(z\) distinct from the terminals. Indeed at a terminal the
sum of the two unit vectors to the others has length greater than
one, giving a direction of strict decrease. At \(z\) the three
unit vectors to the terminals sum to zero, so the rays meet at
\(120^\circ\). At an angle of exactly \(120^\circ\) the vertex
itself minimizes by convexity. Add a third ray opposite the sum
of the two unit vectors there. Let \(r_i\) be the three radii
and put \(r=\max_i r_i\). Extend the three rays to radius \(r\).
Transporting the three outputs to these new terminals by private
links costs \(n(3r-S)\). Independent one-time pads preserve secrecy.
The equilateral lower bound gives \(C_{\rm cl}\ge S\).

When \(\theta\ge120^\circ\), the minimizing star is at \(T_2\),
since \(|u_0+u_1|\le1\), and \(S=d_0+d_1\).
Project all sites onto the closed wedge of angle \(\theta<\pi\)
with these boundary rays, then multiply every polar angle measured
from one boundary by \(\theta'/\theta\), with
\(0<\theta'\le\theta\). Distances cannot increase by the cosine
law. Taking \(\theta'=120^\circ\) proves the classical lower
bound also here. For collinear terminals project to the line and
integrate the cut bound between the two extreme terminals. Each
separating cut costs at least \(n-o(n)\) by the same entropy
argument with two complementary sets, using an output at each
extreme. The quantum version follows from the rank bound below.
This proves the assertion about \(C_{\rm cl}\).

\subsection{A first quantum saving}

Here is a small example that will also locate the critical angle.
Place a helper \(H_i\) opposite each terminal \(T_i\).
Join \(H_i\) to each of the other two terminals with weight \(1/2\)
and join each pair of helpers with weight \(1/4\). Weights are
Bell bits per output bit. Nilsson's six-site construction
\cite[\S2 and (15)]{Nilsson} realizes these weights.
For an equilateral triangle of radius one centered at zero, take
\(H_i=-tT_i\). The cost is
\[
               3\sqrt{1-t+t^2}+\frac{3\sqrt3}{4}t.
\]
Its derivative at \(0+\) is negative. For a general triangle with
angles below \(120^\circ\), use this saving on the three rays from
the minimizing star at radius \(\min_i r_i>0\), then teleport
outward the remaining distances. This beats \(S\).

For angle \(120^\circ\), choose
\(u_0=(\sqrt3/2,1/2),\ u_1=(-\sqrt3/2,1/2)\).
Set \(H_0=t(-1,4), H_1=t(1,4), H_2=t(0,8)\).
The right derivative of cost at zero is
\[
       \tfrac32\sqrt{17}+\tfrac12-\sqrt3/2-6<0 .
\]
The saving persists for angles slightly larger than \(120^\circ\).
Wedge contraction for fixed \(d_0,d_1\) preserves every strict
saving relative to \(d_0+d_1\) as the angle decreases.

\section{A network of triangular meshes}\label{sec:grid}

We first separate the choice of links from the positions of the
laboratories. A triangular mesh with \(N\) helpers on each side
will deliver \(2N\) GHZ bits. Each terminal shares exactly \(2N\)
Bell pairs with the helpers along its side. The construction attains all three terminal cut bounds at once.

Let \(N\ge2\) be an integer and let \(e_0,e_1,e_2\) be the three
coordinate vectors. The helpers of \(G_N\) are indexed by
\[
 \mathcal H_N=\{(i,j,N-1-i-j): i,j\in\mathbb Z_{\ge0},\ i+j<N\}.
\]
Join helpers \(a,b\) by a \emph{mesh edge} if \(a-b=e_i-e_j\)
for distinct \(i,j\). Write \(\mathcal E_N\) for the set of these
unordered edges. For \(i=0,1,2\), join \(T_i\) to every helper
\(a\) with \(a_i=0\). These \(N\) links form the \emph{fan} at
\(T_i\). A corner helper belongs to two fans.

\begin{theorem}\label{thm:grid}
For every \(N\ge2\), one Bell pair per mesh edge and two per fan
edge of \(G_N\) suffice to produce \(2N\) perfect GHZ bits at
\(T_0,T_1,T_2\) by deterministic LOCC in a single use.
This is the maximum exact yield.
\end{theorem}

Thus if \(z_a\) is the position of helper \(a\), the cost per GHZ bit
of this protocol is
\begin{equation}\label{eq:grid-cost}
 \mathcal C_N(z)=
 \frac{1}{2N}\sum_{\{a,b\}\in\mathcal E_N}|z_a-z_b|
 +\frac1N\sum_{i=0}^2\ \sum_{\substack{a\in\mathcal H_N\\a_i=0}}
                  |z_a-T_i|.
\end{equation}
In particular, placing every helper at \(T_2\) gives
\(|T_0-T_2|+|T_1-T_2|\). We abbreviate the triple
\((i,j,N-1-i-j)\) to \((i,j)\) when specifying positions. The fans
at \(T_0,T_1,T_2\) then lie along \(i=0\), \(j=0\) and \(i+j=N-1\),
respectively.

The case \(N=2\) is Nilsson's six-site network \cite{Nilsson}.
For larger \(N\) we apply his construction of alternating forms
to a mesh with the terminals outside the three sides. The plane
drawing in Figure~\ref{fig:grid} serves only to specify incidences.
The protocol works for every placement in \eqref{eq:grid-cost}.

\subsection{How the links carry commuting measurements}

We recall the GHZ part of Nilsson's measurement lemma. The checks
are indexed by vectors over \(\mathbb F_2\). A bilinear form \(L\)
is alternating if \(L(v,v)=0\) for every \(v\).
Take a space \(X\) of dimension \(m\), put \(Y=X^*\oplus X^*\)
and write \(v=(x,y_0,y_1)\in V=X\oplus Y\).
Define alternating forms by
\[
 B_i(v,v')=y_i'(x)+y_i(x')\quad (i=0,1),\qquad B_2=0.
\]

\begin{lemma}[{\cite[Lemma~10]{Nilsson}}]\label{lem:grid-measure}
Suppose that each edge \(e\) of a three-terminal network carries
\(c_e\) Bell pairs and is assigned an alternating form \(L_e\) on
\(V\) of rank at most \(2c_e\). Suppose the sum of incident forms
is zero at every helper and \(B_j+B_k\) at \(T_i\), where
\(\{i,j,k\}=\{0,1,2\}\). Then deterministic LOCC produces \(m\)
perfect GHZ bits at the terminals.
\end{lemma}

\begin{proof}
The value \(L_e(v,v')\) will record the commutation sign of two
measurements on one end of the link. Label the Hermitian Pauli
matrices \(I,\mathsf X,\mathsf Z,\mathsf Y\) by \(00,10,01,11\),
respectively. Exchanging two Paulis with labels \((a,b)\) and
\((a',b')\) contributes the sign \((-1)^{ab'+ba'}\).
A form of rank \(2d\) is a sum of \(d\) terms
\[
 \alpha(v)\beta(v')+\beta(v)\alpha(v')
\]
with \(\alpha,\beta\) linear. Indeed, two vectors pairing to one
span a nondegenerate plane. Split it off and repeat on its orthogonal
complement until the remaining form vanishes. For each term use
one Bell pair with label \((\alpha(v),\beta(v))\) at both ends.

Take the \(3m\) coordinate vectors \(v\) in a basis of \(X\) and
the two copies of its dual basis. At each laboratory the check
for \(v\) uses the product of the indicated Paulis on its ends
of the links. Each terminal also prepares \(m\) local Bell pairs,
setting one half of each aside for output. Include in its check
the Paulis on the other halves with labels, in terminal order,
\[
              (x,y_1),\qquad (x,y_0),\qquad (x,y_0+y_1).
\]
Their commutation forms are \(B_1,B_0,B_0+B_1\), respectively.
They cancel the incident sums, so the checks at each laboratory
commute and can be measured jointly.

For a fixed check, multiply all measured operators together with
the indicated Paulis on the output halves. On every initial Bell
pair the two Paulis agree, so the initial state is an eigenvector
with a known sign, one minus sign for each
\(\mathsf Y\otimes\mathsf Y\). All measurement projections preserve
this relation. Broadcasting the measured signs therefore determines
the eigenvalues of the output checks on every branch. On each
triple these checks are
\[
 \mathsf X\otimes\mathsf X\otimes\mathsf X,\qquad
 I\otimes\mathsf Z\otimes\mathsf Z,\qquad
 \mathsf Z\otimes I\otimes\mathsf Z.
\]
The terminals can change the three signs individually using
\(\mathsf Z\) at \(T_2\), \(\mathsf X\) at \(T_1\) and \(\mathsf X\)
at \(T_0\), respectively. With all signs positive the two parity
checks force equal bits and the first check forces equal amplitudes.
The common eigenspace on the outputs is one-dimensional, so the
resulting GHZ states are independent of all measured systems.
\end{proof}

\subsection{The faces of the mesh}

Let \(\{i,j,k\}=\{0,1,2\}\).
Draw the helper triangle with a fan outside each side. Join the
terminals in pairs by three temporary exterior arcs as in
Figure~\ref{fig:grid}. They carry no Bell pairs. Place the form
\(B_i\) in the sector between \(T_j\) and \(T_k\) at the helper
corner \((N-1)e_i\). Once every inner face also has a form,
take \(L_e\) to be the difference between the two forms on either
side of \(e\). Subtraction equals addition over \(\mathbb F_2\).
Around a helper the differences telescope to zero. At \(T_i\)
the fan runs from the sector with form \(B_j\) to that with
form \(B_k\), giving exactly the required sum.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
   link/.style={draw=sea,line width=.85pt},
   fan/.style={draw=ink,line width=1.8pt},
   aux/.style={draw=black!65,dashed,line width=.65pt},
   term/.style={circle,inner sep=0pt,minimum size=7.5mm,fill=ink,text=white},
   helper/.style={circle,inner sep=0pt,minimum size=3.2mm,
                  fill=white,draw=sea,line width=.95pt},font=\small]
 \foreach \i/\j in {0/0,1/0,0/1,2/0,1/1,0/2,3/0,2/1,1/2,0/3}
    \coordinate (h\i\j) at ({\j-\i},{1.45*(3-\i-\j)});
 \coordinate (t0) at (4.25,3.4);
 \coordinate (t1) at (-4.25,3.4);
 \coordinate (t2) at (0,-1.95);
 \draw[aux] (t1) .. controls (-2.1,6.3) and (2.1,6.3) .. (t0)
                 .. controls (5.4,-.8) and (3.9,-2.35) .. (t2)
                 .. controls (-3.9,-2.35) and (-5.4,-.8) .. (t1);
 \fill[ocher!16] (h00)--(h01)--(h10)--cycle;
 \draw[link] (h10)--(h01) (h20)--(h11)--(h02)
             (h30)--(h21)--(h12)--(h03)
             (h00)--(h10)--(h20)--(h30)
             (h01)--(h11)--(h21) (h02)--(h12)
             (h00)--(h01)--(h02)--(h03)
             (h10)--(h11)--(h12) (h20)--(h21);
 \foreach \v in {00,01,02,03} \draw[fan] (t0)--(h\v);
 \foreach \v in {00,10,20,30} \draw[fan] (t1)--(h\v);
 \foreach \v in {30,21,12,03} \draw[fan] (t2)--(h\v);
 \foreach \v in {00,10,01,20,11,02,30,21,12,03} \node[helper] at (h\v) {};
 \foreach \v in {0,1,2} \node[term] at (t\v) {\(T_\v\)};
 \node at (0,4.95) {\(4e_2\)};
 \node at (-3.35,-.54) {\(4e_0\)};
 \node at (3.35,-.54) {\(4e_1\)};
 \node at (0,3.45) {\(\tau\)};
 \node at (1.67,3.53) {\(\tau-e_0\)};
 \node at (-1.67,3.53) {\(\tau-e_1\)};
 \node at (0,2.38) {\(\tau-e_2\)};
\end{tikzpicture}
\caption{The ten helpers of \(G_4\) have coordinate sum three.
Thin links carry one Bell pair and thick links two.
Dashed arcs delimit sectors with face labels \(4e_i\).
The shaded triangle \(\tau=(1,1,3)\) meets the two fan faces
\(\tau-e_0,\tau-e_1\) and the mesh face \(\tau-e_2\).}
\label{fig:grid}
\end{figure}

We label the faces by triples \(t\) of sum \(N\) or \(N+1\).
The sector with form \(B_i\) has label \(Ne_i\).
With \(\mathbf 1=(1,1,1)\), the inner labels are as follows.
All indices are nonnegative and \(i,j,k\) are distinct.
\[
\begin{array}{ll}
\text{vertices of the face}&\text{label}\\ \midrule
 c+e_0,\ c+e_1,\ c+e_2 & c+\mathbf 1\\
 b+e_0+e_1,\ b+e_1+e_2,\ b+e_2+e_0 & b+\mathbf 1\\
 T_i,\ c+e_j,\ c+e_k\quad(c_i=0) & c+e_j+e_k
\end{array}
\]
Here \(\sum c_i=N-2\) and \(\sum b_i=N-3\), so the second row
is absent for \(N=2\). Only the first row has sum \(N+1\), with
all three entries positive.

Across the mesh edge \(c+e_j,c+e_k\) the labels are \(t=c+\mathbf 1\)
and \(t-e_i\). The second face belongs to the fan if \(c_i=0\)
and has index \(b=c-e_i\) otherwise. Across the fan edge
\(T_i,a\) the labels are \(a+e_j\) and \(a+e_k\), including at
the ends where one is a sector label. We need rank at most two
in the first comparison and at most four in the second.

\subsection{One binary construction for all faces}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Set \(m=2N\). We use Nilsson's coefficient flags and binary
pairing \cite[\S\S6.3--6.5, Lemma~11]{Nilsson}. To see why they
handle the three fans, we give the construction for our labels.

Let \(E\) be the dual of the binary polynomials of degree below \(N\).
Form three ordered bases of \(E\) by taking coefficient functionals
in ascending powers of \(z\), in descending powers of \(z\) starting
at \(N-1\), and in ascending powers of \(z+1\), respectively.
Write \(E_i(p)\) for the span of the first \(p\) members of list \(i\).
Whenever \(p+q+r=N\), we have
\[
            E_0(p)\oplus E_1(q)\oplus E_2(r)=E.
\]
Indeed, a polynomial annihilated by these lists has degree below
\(N-q=p+r\) and is divisible by \(z^p(z+1)^r\), so vanishes.
The lists have \(N\) entries in total.

For a positive triple \(t=(p,q,r)\) of sum \(N+1\), the three lists
have a unique nonzero relation. Write it as \(v_0+v_1+v_2=0\)
with \(v_i\in E_i(t_i)\). We can choose a single bilinear pairing
\(J:E\times E\to\mathbb F_2\) with \(J(v_0,v_1)=1\) for every
such triple. In the first two ordered bases the last coefficients
of \(v_0,v_1\) are both one, since deleting either last entry
leaves a basis. Hence the equation for \(t\) involves \(J_{pq}\)
with coefficient one, and every other entry involved has smaller
index sum. Process \(p,q\) in order of increasing \(p+q\).
As \(r=N+1-p-q\), each step determines a fresh entry. Set any
unused entries to zero.

Take \(X=E\oplus E\) and write \(w_i=(w_i^{(1)},w_i^{(2)})\in X\).
For each label put
\[
 W_t=\bigoplus_{i=0}^2 \big(E_i(t_i)\oplus E_i(t_i)\big)
           \subset X^3,\qquad
 \pi(w,y)=(w_0+w_1+w_2,y).
\]
On \(X^3\oplus Y\) take the alternating form
\begin{align*}
 \Omega((w,y),(w',y'))={}&
 J(w_0^{(1)},(w'_1)^{(2)})+J((w'_0)^{(1)},w_1^{(2)})\\
 &+\sum_{i=0}^1\big(y_i'(w_i)+y_i(w'_i)\big).
\end{align*}
For each label we will choose a linear map \(s_t:V\to W_t\oplus Y\)
with \(\pi s_t=\mathrm{id}_V\). Thus \(s_t\) decomposes \(x\) into
three summands and leaves \(y\) unchanged. The face form is
\[
             F_t(v,v')=\Omega(s_tv,s_tv').
\]

\paragraph{Labels of sum \(N\) and the fans.}
Here \(\pi\) is an isomorphism from \(W_t\oplus Y\) to \(V\).
Take its inverse for \(s_t\). At \(Ne_i\) only \(w_i=x\) can be
nonzero among the three summands, giving \(F_{Ne_i}=B_i\).
For the fan edge \(T_i,a\), the two inverse maps agree whenever
\(x\) belongs to
\[
          \sum_{\ell=0}^2 \big(E_\ell(a_\ell)\oplus E_\ell(a_\ell)\big)
                    \subset X .
\]
Indeed both decompositions use the same shorter lists there.
In each copy of \(E\) these lists are independent, since adding
the next member of list \(j\) gives a basis.
Thus the two lifts agree on a subspace of \(V\) of codimension
two. Their forms agree on pairs of vectors from this subspace.
In an adapted basis the difference is supported on two rows
and two columns, hence has rank at most four.

\paragraph{Labels of sum \(N+1\) and the mesh edges.}
Now \(\pi\) on \(W_t\oplus Y\) has a two-dimensional kernel
\(R_t\), generated by putting the relation \((v_0,v_1,v_2)\)
in the first or second copy of \(E\), with \(y=0\).
These generators pair to one under \(\Omega\) by the choice of
\(J\). Hence \(R_t\) is nondegenerate. Its orthogonal complement
inside \(W_t\oplus Y\) maps isomorphically onto \(V\). Let \(s_t\)
be the inverse on this complement. For each of the three neighbors
\(t-e_i\), the difference \(D_i=s_{t-e_i}-s_t\) takes values in
\(R_t\). The mixed terms with \(s_t\) vanish by orthogonality, so
\[
   (F_{t-e_i}-F_t)(v,v')=\Omega(D_iv,D_iv').
\]
The difference has rank at most \(\dim R_t=2\).
Thus one choice of form on the central face
meets all three edge budgets simultaneously.

The face differences now satisfy Lemma~\ref{lem:grid-measure}.
It gives the claimed \(2N\) bits. Across the cut isolating any
terminal the initial Schmidt rank is \(2^{2N}\). Each refined
LOCC branch acts by a product map across that cut and cannot
increase this rank. Producing \(m'\) perfect GHZ bits requires
rank at least \(2^{m'}\), proving maximality.
\end{proof}

\section{Displacements of the mesh}\label{sec:displace}

For the rest of the proof write
\[
 u_0=(\cos\delta,\sin\delta),\qquad
 u_1=(-\cos\delta,\sin\delta),\qquad
 \theta=\pi-2\delta .
\]
For any absolutely continuous planar curve \(B\) on \([0,1]\) put
\begin{equation}\label{eq:cost}
 \mathcal L(B)=\frac12\int_0^1
       \big(|B'|+|(\lambda B)'|+|((1-\lambda)B)'|\big)\,d\lambda .
\end{equation}
Here and below primes denote differentiation in \(\lambda\).
Each of the three lengths in \eqref{eq:cost} comes from one
direction of edges in the mesh.

\begin{lemma}\label{lem:trial}
If
\begin{equation}\label{eq:improve}
          \mathcal L(B)< u_0\cdot B(0)+u_1\cdot B(1),
\end{equation}
then every sufficiently large mesh admits a placement of cost
less than \(d_0+d_1\) per bit.
\end{lemma}
\begin{proof}
Linear interpolation on a fine partition keeps the endpoints
and approximates \(B'\) in \(L^1\), since the new derivative is
the interval average of the old one. Thus it suffices to work
with a fixed piecewise linear \(B\).

For the helper \((i,j,N-1-i-j)\) in row \(r=i+j>0\) use the
position \(tB(i/r)/r\), leaving the helper in row zero at the
origin. Multiply the cost per bit by \(N\). We compute its right
derivative at \(t=0\). In row \(r\), away from the finitely many
cells meeting a corner of \(B\), the difference of the displacement
vectors on a horizontal step is \(B'(\lambda)/r^2\),
where \(\lambda=i/r\). On the two steps to the next row, the
changes are
\[
       \frac{((1-\lambda)B)'(\lambda)}{r^2}+O_B(r^{-3}),
       \qquad
       -\frac{(\lambda B)'(\lambda)}{r^2}+O_B(r^{-3}).
\]
For example incrementing \(i\) changes \(i/r\) by
\((1-\lambda)/(r+1)\), and changes the factor \(1/r\) by
\(-1/(r(r+1))\). The exceptional cells contribute \(O_B(r^{-2})\)
in total per row by Lipschitz continuity. Summing the three norms
with weight \(1/2\), the derivative from the interior edges in this
row is \(\mathcal L(B)/r+O_B(r^{-2})\) by Riemann summation.
Omitting the last row's outward steps, including row zero and
adding the \(T_2\) fan together change the sum by \(O_B(1)\).

The links to \(T_0,T_1\) have \(i=0,j=0\), respectively.
They contribute the two endpoint projections with a minus sign
and the same harmonic sum. Thus the derivative is
\[
 \big(\mathcal L(B)-u_0\cdot B(0)-u_1\cdot B(1)\big)\ln N+O_B(1).
\]
Fix \(N\) large enough to make this negative, then choose \(t>0\)
small. The cost per bit at \(t=0\) was \(d_0+d_1\).
\end{proof}

\subsection{A balanced curve}

For a curve \(A\), let \(P,Q,R\) denote the unit tangents to
\(A,\lambda A,(1-\lambda)A\), respectively.
Set
\begin{equation}\label{eq:DE}
       D=(P-R)/2,\qquad E=(P-Q)/2,\qquad H=(Q+R)/2 .
\end{equation}
The following balance condition will serve both sides of the proof.
Its proof is in Section~\ref{sec:shoot}.

\begin{lemma}\label{lem:curve}
There exist \(0<\delta_*<\pi/2\) and an absolutely continuous
curve \(A\), with absolutely continuous unit tangents \(P,Q,R\)
defined at the ends by limits, satisfying, for \(\delta=\delta_*\),
\begin{align}
       P'+\lambda Q'+(1-\lambda)R'&=0\quad\text{a.e.},\label{eq:bal}\\
       P(0)=R(0)&=-u_0,\qquad P(1)=Q(1)=u_1.\label{eq:end}
\end{align}
The endpoints of \(A\) are reflections in the vertical axis,
with \(A(0)=(\cos\phi_0,\sin\phi_0)\) and
\(\delta_*<\phi_0<\pi/2\).
The vector \(P\) lies on the minor arc from \(Q\) to \(R\).
The derivatives \(D',E'\) are nonzero on each open half of
the interval and have continuous unit directions, extended by
limits at the ends and the midpoint. For every \(0\le l<h\le1\)
the directions of \(D'(l)\) and \(E'(h)\) are linearly independent.
\end{lemma}

Figure~\ref{fig:balanced} shows the curve and the terminal rays.
Set
\(g=(P+\lambda Q+(1-\lambda)R)/2\). Then \(g'=(Q-R)/2\).
Taking scalar products of the three velocities with their unit
tangents in \eqref{eq:cost} gives
\[
    \mathcal L(A)=\int_0^1(g\cdot A'+g'\cdot A)\,d\lambda
                =[g\cdot A]_0^1=u_0\cdot A(0)+u_1\cdot A(1).
\]
Now keep \(A\) fixed and increase \(\delta\) slightly. The right
side \(2\cos(\phi_0-\delta)\) strictly increases. Lemma~\ref{lem:trial}
then gives a strict improvement on \(d_0+d_1\) for angles just below
\(\theta_*=\pi-2\delta_*\). Wedge contraction preserves the improvement
relative to \(d_0+d_1\) at every smaller angle. Below \(120^\circ\)
the equilateral construction of Section~\ref{sec:classical} gives
a strict improvement over \(S\) itself. To identify the threshold we must still rule
out any other way of beating these two straight links at \(\theta_*\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=5.75,>=Stealth,font=\small]
\coordinate (o) at (0,0);
\coordinate (m) at (0,.38554);
\foreach \s in {1,-1}{
 \begin{scope}[xscale=\s]
 \draw[sea,->,thick] (0,0)--(.91611,.40093);
 \draw[ink!55,densely dashed] (0,0)--(.7639,.64534);
 \draw[ink,very thick] plot[smooth] coordinates {
 (.76390,.64534) (.68203,.60953) (.60780,.57717)
 (.54055,.54809) (.47958,.52209) (.42420,.49897)
 (.37375,.47852) (.32755,.46053) (.28498,.44483)
 (.24544,.43122) (.20832,.41955) (.17306,.40967)
 (.13905,.40148) (.10564,.39491) (.07207,.38996)
 (.03735,.38674) (0,.38554)};
 \fill[ink] (.76390,.64534) circle(.55pt);
 \end{scope}}
\draw[sea] (23.635:.14) arc(23.635:156.365:.14);
\node[sea] at (0,.079) {\(\theta_*\)};
\node[below] at (o) {\(0\)};
\node[right,sea] at (.91611,.40093) {\(u_0\)};
\node[left,sea] at (-.91611,.40093) {\(u_1\)};
\node[above,ink] at (.7639,.64534) {\(A(0)\)};
\node[above,ink] at (-.7639,.64534) {\(A(1)\)};
\draw[ocher,thick,->] (m)--++(180:.209) node[below] {\(P\)};
\draw[ocher,thick,->] (m)--++(118.56:.209) node[above] {\(Q\)};
\draw[ocher,thick,->] (m)--++(241.44:.209) node[left] {\(R\)};
\fill[ocher] (m) circle(.55pt);
\node[above right] at (m) {\(A(1/2)\)};
\end{tikzpicture}
\caption{The balanced curve runs from right to left. The three
arrows at its midpoint point along the velocities of \(A,\lambda A\)
and \((1-\lambda)A\). The dashed radii lie inside the terminal rays.
The drawing uses the polynomial approximation in Appendix~\ref{app:num}.}
\label{fig:balanced}
\end{figure}
\section{The lower bound for arbitrary networks}\label{sec:extension}

Assume for now that \(\theta=\theta_*\), without assuming that
\(\theta_*\ge120^\circ\). We will prove that every reliable network
costs at least \(d_0+d_1\) per bit in the limit. This claim will
itself put \(\theta_*\) above \(120^\circ\).

\subsection{Turning cuts into face coordinates}\label{sec:faces}

Write \(F_n\) for squared fidelity. If we separate one terminal
from the other two, the total number of Bell bits crossing the cut
is at least \(n+\log_2 F_n\). Indeed, a unit vector of Schmidt rank
\(r\) has squared overlap at most \(r/2^n\) with the target, and
product maps cannot increase Schmidt rank. For a partition into
three groups, one per terminal, the crossing sum is at least
\(2(n+\log_2 F_n)\) by the finite partition inequality.
After grouping, the deterministic bound and the argument below
are due to Shekhar and Elkouss \cite[Theorem~2.2 and \S8]{SE}.
Qian's heralded inequality \cite[Theorem~1(a)]{QianForest}
specializes to it with success probability one. See also
\cite{IRT,Nilsson} for terminal capacity bounds.

To see the uniformity in graph size and link dimensions,
merge the laboratories in each part and absorb internal resources. Let \(d\) be the product of crossing dimensions.
After refining discarded outputs, write \(A_s,B_s,C_s\) for the
local maps in branch \(s\) and \(b_{si}\) for its amplitude at
\(iii\). Each amplitude is \(d^{-1/2}\) times the trace of the product
of the three reshaped rows. Its absolute value is at most
\(d^{-1/2}\) times the product of their Euclidean norms.
H\"older and the trace of the Kraus completeness relation give
\[
 \sum_s\left(\sum_i |b_{si}|^{2/3}\right)^3
 \le d^{-1}\sum_s\|A_s\|_2^2\|B_s\|_2^2\|C_s\|_2^2\le d ,
\]
where the matrix norms are Frobenius. Since
\(\sum_{s,i}|b_{si}|^2\le1\), H\"older on each diagonal and
Cauchy--Schwarz across branches give
\[
 2^n F_n=\sum_s\left|\sum_i b_{si}\right|^2\le \sqrt d .
\]

Normalize the edge capacities by setting
\(c_e=(\log_2 D_e)/(n+\log_2 F_n)\) for large \(n\). All binary
and ternary partitions as above now cost at least one and two,
respectively. Project onto the closed triangle, identify coincident
sites and subdivide the projected links at intersections, adding
capacities on overlapping segments. This does not increase
\(\sum_e c_e l_e\). The inequalities persist since every chain
whose ends have distinct labels crosses between labels at least once.
This step uses only the partition inequalities. It need not preserve
the protocol.

Keep the connected component containing the terminals. Add three
temporary arcs just outside the triangle following its three sides.
In counterclockwise order starting from \(T_2\), name them
\(B,C,A\). In the plane dual delete the exterior vertex and its
three incident edges, marking their remaining ends by \(B,C,A\).
The dual edges have lengths equal to the capacities they cross.

Each path between distinct marks has length at least one. A
simple such path closes through the exterior vertex to separate
one terminal from the others, since the closed curve crosses the
two temporary arcs at that terminal and misses the third.
This argument also rules out coincident marks. Each tree spanning
the three marks has length at least two. Indeed, deleting all
primal edges crossed by the tree separates the terminals pairwise,
by applying the path argument three times. The resulting components
can be assigned to three parts at no extra cost.

For a dual vertex let \(d_X'\) be its distance to mark \(X\)
and put \(p_X=(1-d_X')_+\). Each \(p_X\) changes by at most
the length of a dual edge across that edge. The three coordinates
sum to at most one. If all are positive, three shortest paths to
the marks contain a spanning tree of the marks, so
\(\sum_X d_X'\ge2\). With just two positive coordinates the
path bound suffices. Thus every face has coordinates
\[
    (a,b,w)=(p_A,p_B,1-p_C)
      \quad\text{in}\quad
      \mathcal T=\{a,b\ge0,\ a+b\le w\le1\}.
\]
The marked faces have coordinates \((1,0,1),(0,1,1),(0,0,0)\)
in order \(A,B,C\). We seek a map from this solid tetrahedron
to the Euclidean plane sending them to \(u_1,-u_0,0\) and
contracting the maximum norm.

\subsection{Extending the boundary values}

When the three face coordinates sum to one, \(a+b=w\).
On this face we already have a candidate. The field \(g\)
from Section~\ref{sec:displace} gives the right endpoints,
so set \(\Psi(wt,w(1-t),w)=wg(t)\). Coordinates can sum to
less than one. To extend the formula inside the tetrahedron,
we let two parameters vary independently.

Use \(D,E,H\) from \eqref{eq:DE}. Equation~\eqref{eq:bal} gives
\(H'=-\lambda D'-(1-\lambda)E'\).
For \(w>0\) put \(l=a/w,\ h=1-b/w\), so \(0\le l\le h\le1\).
Define
\begin{align*}
  G(l,h)&=H(0)-\int_0^l tD'(t)\,dt-\int_0^h(1-t)E'(t)\,dt,\\
  \Psi(a,b,w)&=aD(l)+bE(h)+wG(l,h).
\end{align*}
Set \(\Psi(0,0,0)=0\). The map is continuous and has the required
values since \(G(t,t)=H(t)\) and
\(tD(t)+(1-t)E(t)+H(t)=g(t)\). When we differentiate, the terms
containing derivatives of \(l,h\) cancel. Equivalently, integrating
both integrals by parts gives the same formulas without any
derivatives of \(D,E\). The three partial derivatives in the
interior are \(D(l),E(h),G(l,h)\). Thus it suffices to prove
\begin{equation}\label{eq:signs}
       |G(l,h)+\sigma D(l)+\tau E(h)|\le1
            \qquad(\sigma,\tau\in\{-1,1\}).
\end{equation}
Indeed, these sign choices and their negatives give the values of
the derivative on the vertices of the unit cube. We can then
integrate along interior segments and pass to the boundary.

Fix a unit vector \(v\) and maximize the scalar product with \(v\)
of the vector in \eqref{eq:signs} over \(l,h,\sigma,\tau\).
Suppose a maximum occurs with \(l<h\). The variations in \(l,h\)
are integrals of
\[
        (\sigma-l)v\cdot D'(l),\qquad
        (\tau-1+h)v\cdot E'(h).
\]
If \(l>0\), the first scalar product \(v\cdot D'(l)\) must
vanish in the sense that \(v\) is perpendicular to the unit
direction. Otherwise the integrand has a fixed strict sign nearby,
even across the midpoint, and we can increase the objective.
At \(l=0\) both signs of \(\sigma\) maximize because \(D(0)=0\).
If \(v\) were not perpendicular to the limiting direction we
could choose the sign that gives a positive increment to the right.
This argument integrates the derivative and needs no bound
on the speed at the endpoint. The same reasoning for \(h\),
using \(E(1)=0\) at the other endpoint, forces perpendicularity
to the direction of \(E'(h)\). This contradicts Lemma~\ref{lem:curve}.

On the diagonal the four vectors are \(P,Q,R,Q+R-P\). The
first three have norm one. For the fourth, the minor arc property
gives \(P\cdot(Q+R)\ge |Q+R|^2/2\) by projection on the bisector.
This proves \eqref{eq:signs}.

\subsection{Pairing the flow with the positions}\label{sec:pairing}

To each directed edge assign the value of \(\Psi\) on its right
minus the value on its left, using the marked exterior sectors
and ignoring the temporary arcs. This vector \(f_{vw}\) changes
sign under reversal and has length at most \(c_{vw}\).
Its outgoing sum telescopes to zero at every helper.
At \(T_0\) the sum is \(0-(-u_0)=u_0\), and at \(T_1\) it is
\(u_1-0=u_1\). Taking scalar products with the site positions
\(z_v\) and counting each edge once gives
\[
 d_0+d_1=\sum_{\{v,w\}} (z_v-z_w)\cdot f_{vw}
               \le \sum_e c_e l_e .
\]
Since \(F_n\to1\), undoing normalization proves the lower
bound, uniformly even over networks of growing size.

The six-site example now forces \(\theta_*>120^\circ\), since
its saving at \(120^\circ\) survives at smaller angles relative
to \(d_0+d_1\). For larger angles any strict saving could be
transported back to \(\theta_*\) by wedge contraction.
Together with Section~\ref{sec:displace} this proves the
dichotomy subject to Lemma~\ref{lem:curve}. In particular any
two choices in that lemma give the same \(\delta_*\).

\subsection{Why the number of helpers must grow}\label{sec:bounded}

\begin{proof}[Proof of Corollary~\ref{cor:bounded}]
The map \(\Psi\) need only contract distances between the face
coordinates of the network at hand. With a bound on the number of
helpers, we can reduce these coordinates to a finite set. We will
see that every distance constraint on this set that is tight at
\(\theta_*\) remains valid when the terminal rays move.

\emph{Finitely many coordinates.}
Suppose \(F_n>2^{-n}\), since otherwise the bound is immediate.
Combine parallel links before projecting the network as in
Section~\ref{sec:faces}. With at most \(k+3\) sites there are at most
\(\binom{k+3}{2}\) segments. Two segments meet in at most one point
unless they overlap, in which case we subdivide at the endpoints
of the overlap. Thus the size of the plane graph is bounded in
terms of \(k\). There are only finitely many such graphs with cyclic
edge orders and marked exterior sectors, up to isomorphism.

For each graph truncate every normalized capacity at two.
The binary and ternary partition inequalities still hold, and
the cost can only decrease. These inequalities and the bounds
\(0\le c_e\le2\) define a polytope independent of the site positions.
For fixed positions the cost is linear in \(c\), so it suffices
to prove the lower bound at each vertex of this polytope. The dual
lengths, hence the face coordinates, are then fixed. Taking all
graphs and all vertices gives a finite set \(X_k\subset\mathcal T\).

\emph{Equality in the distance bound.}
Let
\[
 L_A=\{(w,0,w):0\le w\le1\},\qquad
 L_B=\{(0,w,w):0\le w\le1\}.
\]
For distinct \(x,y\in\mathcal T\) we claim that
\begin{equation}\label{eq:strict-chord}
       |\Psi(x)-\Psi(y)|<\|x-y\|_\infty
\end{equation}
unless one of these two segments contains both points.

For \(w>0\), integration by parts gives
\[
 \Psi=w\left(H(0)+E(0)+\int_0^l D(t)\,dt-\int_0^h E(t)\,dt\right).
\]
Thus the derivative formulas apply along boundary chords as well.
Where \(a+b<w\), we have \(l<h\) and every inequality
in \eqref{eq:signs} is strict. Indeed a vector of norm one there
would maximize the scalar product with its own direction, a case
excluded in the proof of \eqref{eq:signs}.

On the face \(a+b=w\) with \(a,b>0\), the unit ball of the
maximum norm in the tangent plane has vertices
\[
 \pm(1,0,1),\quad \pm(0,1,1),\quad \pm(1,-1,0).
\]
Their derivative images, up to sign, are
\((P+Q)/2,(P+R)/2,(Q-R)/2\) at \(l=h\).
All three norms are strictly below one since
\(\alpha_Q<\alpha_P<\alpha_R<\alpha_Q+\pi\) in the interior
(Section~\ref{sec:reflect}). Every chord outside the two
exceptional cases has a subinterval of strict contraction.
Integration along the chord proves \eqref{eq:strict-chord}.

\emph{Moving the terminal rays.}
Use the coordinates of Section~\ref{sec:displace} and vary \(\theta\)
near \(\theta_*\). On \(X_k\cap L_A\) set the new values to \(wu_1\)
and on \(X_k\cap L_B\) to \(-wu_0\), using the new directions.
The prescriptions agree at the origin. Keep the other values fixed.
Distances within each segment are unchanged. For all other pairs of
distinct points, \eqref{eq:strict-chord} is strict at \(\theta_*\).
Since \(X_k\) is finite, continuity gives one neighborhood that
works for every pair. It is independent of \(d_0,d_1\).

The marked values are now correct for the new angle. The same
telescoping sum as in Section~\ref{sec:pairing} gives
\(\sum_e c_e l_e\ge d_0+d_1\) at every capacity vertex, hence for
the original network. Choose the neighborhood small enough that
\(\theta>120^\circ\), so \(d_0+d_1=S\). Undoing the normalization
proves the claim.
\end{proof}

The fidelity term matters at finite length. With no helpers,
\(T_2\) can prepare a GHZ state of dimension \(2^n-1\), teleport
the other two shares and embed each local space in dimension \(2^n\).
The squared fidelity is \(1-2^{-n}\), and the cost is
\(S\log_2(2^n-1)\). The saving per bit tends to zero.

\section{Finding the critical angle}\label{sec:shoot}

We prove Lemma~\ref{lem:curve}. The three directions in the lemma
are tied together in two ways. The velocities of \(\lambda A\) and
\((1-\lambda)A\) add to that of \(A\). Their unit tangents must also
satisfy
\begin{equation}\label{eq:shoot-balance}
             P'+\lambda Q'+(1-\lambda)R'=0.
\end{equation}
We first express the velocity constraint by taking slopes in a
rotating frame. The balance equation then determines how fast the
three directions turn. Reflection leaves just one condition to meet
at the midpoint.

\subsection{The three slopes}

Let \(J\) be counterclockwise rotation through \(\pi/2\). Write
\[
 A=r e,\qquad e=(\cos\phi,\sin\phi),\qquad m=1-\lambda,
\]
and seek \(r>0\) and \(\phi'>0\). Primes denote differentiation
in \(\lambda\). For \(0<\lambda<1\), divide each velocity by its
positive \(Je\) component. Write the resulting vectors as
\[
 \tau e+Je,\qquad \tau_1 e+Je,\qquad \tau_0 e+Je
\]
in the frame \(e,Je\), in the order \(A',(\lambda A)',(mA)'\).
The three divisors
are \(r\phi',\lambda r\phi',mr\phi'\). Hence
\[
 \tau_1=\tau+\frac{1}{\lambda\phi'},\qquad
 \tau_0=\tau-\frac{1}{m\phi'}.
\]
Equivalently, with \(\Delta=\tau_1-\tau_0>0\), the relations to impose are
\begin{equation}\label{eq:shoot-slopes}
 \tau=m\tau_0+\lambda \tau_1,\qquad
 \phi'=\frac{1}{\lambda m\Delta},\qquad
 \frac{r'}r=\tau\phi'.
\end{equation}

Put \(\beta=\arctan \tau\), \(\beta_i=\arctan \tau_i\), taking values in
\((-\pi/2,\pi/2)\), and write \(C,C_i\) for their cosines.
Thus
\begin{equation}\label{eq:shoot-frame}
 P=C(\tau e+Je),\qquad Q=C_1(\tau_1e+Je),\qquad R=C_0(\tau_0e+Je).
\end{equation}
In particular \(P/C=mR/C_0+\lambda Q/C_1\).
This suggests turning \(Q,R\) counterclockwise at speeds
\(q/C_1,q/C_0\), and \(P\) clockwise at speed \(q/C\).
The three angular velocities would give \eqref{eq:shoot-balance}
by applying \(qJ\) to the last vector identity.

To realize these speeds, set
\begin{equation}\label{eq:shoot-turn}
 \beta_i'=\phi'-q/C_i\quad(i=0,1),\qquad
 q=\frac{2\Delta}{C^{-3}+mC_0^{-3}+\lambda C_1^{-3}} .
\end{equation}
The factor two has two sources. Differentiating the weights in
\(\tau=m\tau_0+\lambda \tau_1\) gives \(\Delta\), and
\[
 (m\tau_0^2+\lambda \tau_1^2-\tau^2)\phi'
       =\lambda m\Delta^2\phi'=\Delta .
\]
Since \(\tau_i'=C_i^{-2}\beta_i'\), we obtain
\[
 \tau'= C^{-2}\phi'+2\Delta-q(mC_0^{-3}+\lambda C_1^{-3})
    = C^{-2}\phi'+q C^{-3}.
\]
Thus \(\beta'=\phi'+q/C\). The angle of \(P\) is
\(\phi+\pi/2-\beta\), with the analogous formulas for \(Q,R\).
We have proved that \eqref{eq:shoot-slopes} and
\eqref{eq:shoot-turn} give
\begin{equation}\label{eq:shoot-rotations}
 P'=-\frac qC JP,\qquad
 Q'=\frac q{C_1}JQ,\qquad R'=\frac q{C_0}JR .
\end{equation}

\subsection{A scalar equation at the midpoint}

At the left endpoint we want \(\tau_0\) finite and \(\tau_1\) tending to
\(+\infty\), so that \(P\) meets \(R\) while \(Q\) points along
\(A\). To keep the unknowns finite, on the first half of the curve
put
\[
 \lambda=t^3/2,\qquad x=\sin\beta_0,\qquad
 y=\sqrt{1-x^2},\qquad w=ty\Delta,\qquad 0\le t\le1.
\]
The cube in this change of variable compensates for the inverse
cube of \(C_1\) in \eqref{eq:shoot-turn}. Indeed, take nonnegative
square roots in
\[
 K^2=t^2+2txw+w^2,\qquad
 L^2=1+t^2xw+t^4w^2/4,\qquad Z=L^3+m+K^3/2 .
\]
For \(t>0,\ |x|<1,\ w>0\) we recover
\[
 \begin{array}{lll}
 \tau_0=x/y, & \tau_1=(tx+w)/(ty), & \tau=(x+t^2w/2)/y,\\[2pt]
 C_0=y, & C_1=ty/K, & C=y/L .
 \end{array}
\]
In particular \(q=2wy^2/(tZ)\).

Dots denote derivatives in \(t\). The two unknowns \(x,w\) obey
the closed system
\begin{equation}\label{eq:shoot-system}
 \begin{aligned}
 \dot x&=3(1-x^2)\left(\frac1{mw}-\frac{tw}{Z}\right),\\
 t\dot w&=w+\frac{3(w+tx)}{m}
              -\frac{3w}{Z}\big(K^3-t^3-t^2xw\big).
 \end{aligned}
\end{equation}
To check the substitution, \eqref{eq:shoot-turn} gives
\[
 \dot\beta_0=3y\left(\frac1{mw}-\frac{tw}{Z}\right),\qquad
 \dot\beta_1=3y\left(\frac1{mw}-\frac{wK}{Z}\right).
\]
Use \(\dot x=y\dot\beta_0\) and differentiate \(w=ty\Delta\) to get
\[
 t\dot w=w-tw\,x\dot x/y^2
             +t^2 y(C_1^{-2}\dot\beta_1-C_0^{-2}\dot\beta_0).
\]
Substitution gives the second line of \eqref{eq:shoot-system}.
These operations are reversible in the indicated open range.
After solving for \(x,w\), the remaining equations are
\begin{equation}\label{eq:shoot-integrals}
 \dot\phi=\frac{3y}{mw},\qquad
 \frac{\dot r}{r}=\frac{3(x+t^2w/2)}{mw}.
\end{equation}

For reflection in the vertical axis, \(A\) must be vertical and
\(A'\) horizontal at \(\lambda=1/2\). We can set \(\phi=\pi/2\)
there by rotation. By \eqref{eq:shoot-slopes} the other condition
is \(\tau=0\). Thus for the solution of \eqref{eq:shoot-system} with
\(x(0)=\xi,\ w(0)=2\) we seek
\begin{equation}\label{eq:shoot}
          \mathcal S(\xi):=x(1)+\tfrac12 w(1)=0,\qquad -1<\xi<1.
\end{equation}
The arguments \(0,1\) in this equation and the initial data refer
to \(t\). In particular \(t=1\) is the midpoint of the curve.

\subsection{Starting at the singular endpoint}

We allow \(-1\le\xi\le1\) in \eqref{eq:shoot-system} to obtain
comparison solutions at the two extremes. Write \(g,f\) for the
right sides, in that order. If \(w\) has a finite positive limit
at zero, then \(f\) must tend to zero. Otherwise \(\dot w\) would
have constant sign and magnitude at least a positive multiple of
\(1/t\) near zero. We therefore need a positive zero of
\[
 f(0,x,w)=w\left(4-\frac{3w^3}{2+w^3/2}\right).
\]
This gives \(w=2\), where \(f_w=-4\) and \(f_t=-x\).
The negative derivative in \(w\) makes the initial value problem
well posed even though the coefficient of \(\dot w\) vanishes.

In fact, write \(z=w-2\) and
\(\mathcal R(t,x,z)=f(t,x,2+z)+4z\). Near \(t=z=0\) the right
sides are smooth for \(x\) in a neighborhood of \([-1,1]\).
Uniformly there,
\[
 \mathcal R=O(t+z^2),\qquad
 \mathcal R_x,\mathcal R_z\longrightarrow0
          \quad\text{as }(t,z)\longrightarrow(0,0).
\]
Multiplying the equation for \(z\) by \(t^3\) gives the integral
equations
\begin{align*}
 x(t)&=\xi+\int_0^t g(v,x(v),2+z(v))\,dv,\\
 z(t)&=t^{-4}\int_0^t v^3\mathcal R(v,x(v),z(v))\,dv .
\end{align*}
The second expression is assigned its limit zero at \(t=0\).
On \(0\le t\le a\) consider continuous pairs starting at
\((\xi,0)\) with \(\max\{|x-\xi|,|z|\}\le b\). The two right
sides differ from the initial constants by \(O(a)\) and
\(O(a+b^2)\), respectively. The first has Lipschitz constant
\(O(a)\) in the uniform norm. The second has constant at most
\(\sup(|\mathcal R_x|+|\mathcal R_z|)/4\), since
\(t^{-4}\int_0^t v^3\,dv=1/4\). Choose \(b\) small, then \(a\)
small. This gives a contraction of the indicated closed set into
itself, uniformly in \(\xi\). Using \(x-\xi,z\) as unknowns puts
all contractions on the same set, so the fixed point depends
continuously on \(\xi\).

For this solution \(M(t)=\max_{v\le t}|z(v)|\) satisfies
\(M(t)\le c(t+M(t)^2)\) for a constant \(c\). Absorbing the
quadratic term gives \(z(t)=O(t)\). Now
\(\mathcal R(t,x(t),z(t))=-\xi t+O(t^2)\), whence
\[
               w(t)=2-\frac{\xi}{5}t+O(t^2).
\]
The differential equation gives \(\dot w(t)\to-\xi/5\), so the
solution is continuously differentiable up to \(t=0\).

\subsection{Continuation and the sign change}

The sides \(x=\pm1\) are invariant by the factor \(1-x^2\) in
\eqref{eq:shoot-system}. Interior solutions stay interior by
uniqueness. For positive \(t,w\) the right sides are locally
Lipschitz on this strip, including at zeros of \(K,L\), since only
the \(3/2\) powers of their squared values occur. Also \(Z\ge m\ge
1/2\) up to \(t=1\).

We claim \(w>t\) throughout. On the line \(w=t\), put
\(\eta=\sqrt{2(1+x)}\), so \(K=t\eta\). There
\[
 \dot w-1=3(1+x)\left(\frac1m-\frac{t^3(2\eta-1)}Z\right).
\]
The expression in parentheses is positive. Indeed,
\[
 Z-mt^3(2\eta-1)
   = L^3+m(1+t^3)+t^3(\eta^3/2-2m\eta).
\]
The last parenthesis is at least \(-8m^{3/2}/(3\sqrt3)\) by
minimization over \(\eta\ge0\), and \(1+t^3\ge2t^3\).
Hence for \(x>-1\) a first contact from above is impossible.
For \(x=-1\) the line \(w=t\) itself solves the equation, so
uniqueness again rules out contact.

For large \(w\) the fraction \((K^3-t^3-t^2xw)/Z\) stays uniformly
bounded, since \(K\ge w-t\) and \(Z\ge K^3/2\). Thus
\(\dot w/w\) is bounded on each interval separated from zero.
There is no escape to infinity, and the solutions continue to
\(t=1\). Ordinary continuous dependence away from zero now shows
that \(\mathcal S\) is continuous on \([-1,1]\).

We have \(\mathcal S(1)>0\). At \(\xi=-1\), where \(x\equiv-1\), use the
upper comparison function
\[
                 W(t)=2+t/2-2t^2/3 .
\]
It starts with slope \(1/2>\dot w(0)=1/5\) and ends below two.
To check that it stays above the solution we give the polynomial
sign calculation. Along \(W\) we have \(K=W-t>0\) and
\(L=1-t^2W/2>0\), since \(W-t\) decreases to \(5/6\) and
\(t^2W\) increases to \(11/6\). With \(Z=L^3+m+K^3/2\) the
residual \(G=mZ(t\dot W-f(t,-1,W))\) is
\[
 G=\big(tm\dot W-W(m+3)+3t\big)Z
                        +3mW(K^3-t^3+t^2W).
\]
Expanding \(10368G=\sum_{j=1}^{17}a_j t^j(1-t)^{17-j}\)
gives the following coefficients in increasing order of \(j\),
read across rows.
\[
 \begin{array}{rrrrr}
 93312&1508544&11312784&52071660&164157084\\
 374711808&638769984&827201380&820323336&623796045\\
 362154271&158921739&51815397&12194317&1964991\\
 194403&8865&&&
 \end{array}
\]
For instance, these are the coefficients of \(v^j\) in
\(10368(1+v)^{17}G(v/(1+v))\). Thus \(G>0\) for \(0<t\le1\).
At a first contact with \(W\) we would have \(\dot w<\dot W\),
which is impossible from below. This proves \(w(1)<11/6\) and
\(\mathcal S(-1)<0\). The intermediate value theorem supplies an interior
root of \eqref{eq:shoot}.

\subsection{Reflection and endpoint behavior}\label{sec:reflect}

Fix such a root. Integrate \eqref{eq:shoot-integrals} with
\(r=1\) at \(t=0\) and \(\phi=\pi/2\) at \(t=1\).
From now on \(r,\phi,A\) and the tangent fields are functions of
\(\lambda\). Extend the curve by
\[
 r(1-\lambda)=r(\lambda),\qquad
 \phi(1-\lambda)=\pi-\phi(\lambda)
 \qquad(0\le\lambda\le1/2).
\]
This reflects \(A\) in the vertical axis. The slopes at
\(1-\lambda\) are \(-\tau,-\tau_1,-\tau_0\) in place of \(\tau,\tau_0,\tau_1\).
The exchange of the two weights and the two cosines preserves
\(\Delta\) and \(q\), so the reflected functions solve
\eqref{eq:shoot-slopes} and \eqref{eq:shoot-turn} on the second
half. At the midpoint \(\tau=0\) and \(\tau_0=-\tau_1\) by
\eqref{eq:shoot}. The two sets of data therefore agree there.
The system in \(r,\phi,\beta_0,\beta_1\) is smooth near these
data, so the joined solution is smooth throughout \(0<\lambda<1\).
All three velocities are nonzero there by their positive
\(Je\) components.

On the closed first half \(y\) is bounded away from zero since
\(|x|<1\) throughout. The unit tangents admit the formulas
\[
 P=\frac{(x+t^2w/2)e+yJe}{L},\qquad
 Q=\frac{(tx+w)e+tyJe}{K},\qquad R=xe+yJe .
\]
In particular \(P(0)=R(0)\) and \(Q(0)=e(0)\). The denominators
are positive even at \(t=0\). Thus \(A,P,Q,R\) have bounded
continuous derivatives in \(t\) on this half. Composing with the
absolutely continuous function \(t=(2\lambda)^{1/3}\) and using
reflection gives absolute continuity on the full interval and
\[
  |A'|+|P'|+|Q'|+|R'|
       =O\big((\lambda(1-\lambda))^{-2/3}\big).
\]
More precisely, \(\dot\phi(0)>0\) in the \(t\) coordinate, so
\(|A'|\) grows as \(\lambda^{-2/3}\) at zero. Consequently
\((\lambda A)'\to A(0)\) and \(|(mA)'|\to\infty\) there.
At one the roles of the two weighted velocities are reversed.
In particular the three speeds have a common positive lower bound.

Use the continuous lifts
\[
 \alpha_P=\phi+\pi/2-\beta,\qquad
 \alpha_Q=\phi+\pi/2-\beta_1,\qquad
 \alpha_R=\phi+\pi/2-\beta_0
\]
with endpoint values taken by limits. By
\eqref{eq:shoot-rotations}, \(\alpha_P\) decreases strictly and
\(\alpha_Q,\alpha_R\) increase strictly. At the midpoint
\(\alpha_P=\pi\). Write \(\phi_0=\phi(0)\). The excess
\(\delta=\alpha_P(0)-\pi\) is therefore positive and is given by
\begin{equation}\label{eq:shoot-angle}
 \delta=\phi_0-\frac{\pi}{2}-\arcsin\xi
       =-\arcsin\xi-\int_0^1
            \frac{3\sqrt{1-x(t)^2}}{(1-t^3/2)w(t)}\,dt,
 \qquad \theta_*=\pi-2\delta .
\end{equation}
Since \(\arcsin\xi>-\pi/2\) and \(\phi\) increases up to the
midpoint, \(0<\delta<\phi_0<\pi/2\). The endpoint angles of
\(P\) are \(\pi+\delta,\pi-\delta\), giving
\[
 P(0)=R(0)=-(\cos\delta,\sin\delta),\qquad
 P(1)=Q(1)=(-\cos\delta,\sin\delta).
\]

The weighted slope relation gives
\(\alpha_Q<\alpha_P<\alpha_R\) in the interior. Moreover,
\(0<\alpha_R-\alpha_Q=\beta_1-\beta_0<\pi\) on the closed
interval. At zero only \(\beta_1\) reaches \(\pi/2\), and at
one only \(\beta_0\) reaches \(-\pi/2\). Thus \(P\) lies on the
minor arc from \(Q\) to \(R\). This also puts the critical angle
strictly above \(2\pi/3\). Indeed, for
\[
              g=\tfrac12(P+\lambda Q+mR)
\]
equation \eqref{eq:shoot-balance} gives \(g'=(Q-R)/2\).
The arc bound implies \(|g'|<1\), so \(g\) is Lipschitz and
\[
       2\sin\delta=|g(1)-g(0)|<1 .
\]

\subsection{Orientation of the derivatives}

For \(D=(P-R)/2,\ E=(P-Q)/2,\ H=(Q+R)/2\), the balance
equation gives \(H'=-\lambda D'-mE'\). By
\eqref{eq:shoot-frame} and \eqref{eq:shoot-rotations},
\[
 D'=q\left(e-\frac{\tau+\tau_0}{2}Je\right),\qquad
 E'=q\left(e-\frac{\tau+\tau_1}{2}Je\right).
\]
These vectors never vanish in the interior. Let \(d_D,d_E\)
be their unit directions, with angles
\[
 \gamma_D=\phi-\arctan\frac{\tau+\tau_0}{2},\qquad
 \gamma_E=\phi-\arctan\frac{\tau+\tau_1}{2}.
\]
Both extend continuously to the endpoints. Monotonicity of
\(\arctan\) gives
\[
 \alpha_Q\le\gamma_E+\pi/2\le\alpha_P
       \le\gamma_D+\pi/2\le\alpha_R .
\]
For \(0\le u<v\le1\) we therefore have
\begin{align*}
 \gamma_E(v)+\pi/2
   &\le\alpha_P(v)<\alpha_P(u)\le\gamma_D(u)+\pi/2\\
   &\le\alpha_R(u)<\alpha_R(v)<\alpha_Q(v)+\pi
       \le\gamma_E(v)+3\pi/2 .
\end{align*}
Thus \(0<\gamma_D(u)-\gamma_E(v)<\pi\), or equivalently
\(\det(d_E(v),d_D(u))>0\). The determinant is also positive when
\(u=v\) in the interior, by the strict order \(\tau_0<\tau<\tau_1\).

At zero, \(q=2wy^2/(tZ)\) shows that \(|D'|\) grows as
\(\lambda^{-1/3}\), whereas the speed in \(t\) tends to zero.
The relevant direction is \(d_D(0)=-JP(0)\). At one the
corresponding direction is \(d_E(1)=-JP(1)\). For example,
\[
  \frac{D(a)-D(0)}{\int_0^a |D'(\lambda)|\,d\lambda}
           \longrightarrow d_D(0)\qquad(a\downarrow0),
\]
since the quotient is a weighted average of the continuous
direction. The same argument applies to \(E(1)-E(1-a)\).
Finally \(|Q+R-P|\le1\), because on the minor arc the projection
of \(P\) onto the bisector is at least that of either endpoint.
This proves the orientation and boundary assertions of
Lemma~\ref{lem:curve}.

\subsection{Uniqueness}

For completeness, the root in \eqref{eq:shoot} is unique. To see
this, pair the three velocities of any absolutely continuous curve
\(B\) with \(P,Q,R\) from a fixed root. With
\(\mathcal L(B)=\tfrac12\int_0^1(|B'|+|(\lambda B)'|+|(mB)'|)
\,d\lambda\), we have
\begin{equation}\label{eq:shoot-support}
 \mathcal L(B)\ge\int_0^1(g\cdot B'+g'\cdot B)\,d\lambda
                       =[g\cdot B]_0^1 .
\end{equation}
For \(B=A\) equality holds, with value \(2\cos(\phi_0-\delta)\).

Suppose two roots give angles \(\delta_1<\delta_2\). Take the
first curve and keep its radius while replacing its polar angle
\(\phi\) by
\[
 \frac{\pi}{2}+k\left(\phi-\frac{\pi}{2}\right),
 \qquad k=\frac{\pi-2\delta_2}{\pi-2\delta_1}<1 .
\]
For each of the three velocities this multiplies the angular
component by \(k\) and preserves the radial component, so the
length functional cannot increase. Yet the right side of
\eqref{eq:shoot-support} for the second root, evaluated on this
curve, is \(2\cos(k(\phi_0-\delta_1))>2\cos(\phi_0-\delta_1)\),
where \(\phi_0\) belongs to the first curve. This is impossible.

For the same \(\delta\), a second solution \(B\) attains equality
in \eqref{eq:shoot-support} for the first. Hence all three
velocities agree in direction throughout the interior, by
continuity and equality in the three scalar product bounds.
Write \(B'=bA'\). Since \(Q,R\) are independent, decomposing
this identity in their directions gives
\((\lambda B)'=b(\lambda A)'\) and \((mB)'=b(mA)'\).
Subtracting \(\lambda B'=b\lambda A'\) from the first identity
gives \(B=bA\). Differentiation now gives \(b'=0\), since \(A\)
never vanishes. The normalization at zero gives \(b=1\), and
\eqref{eq:shoot-angle} recovers the same \(\xi\).

\section{Concluding remarks}

Fix \(d_0=d_1=1\). At angle \(\theta_*-\varepsilon\), with
\(0<\varepsilon<\theta_*-2\pi/3\), let \(h(\varepsilon)\) be
the least number of helpers in a finite deterministic protocol
that produces some positive number of perfect GHZ bits at cost
strictly less than two per bit. Allow arbitrary link dimensions
and arbitrary placements. Theorem~\ref{thm:angle} and
Corollary~\ref{cor:bounded} give
\[
    h(\varepsilon)<\infty,\qquad
    \lim_{\varepsilon\downarrow0}h(\varepsilon)=\infty .
\]
How fast does \(h(\varepsilon)\) grow? In particular, is it bounded
by a polynomial in \(1/\varepsilon\)? The proof of Lemma~\ref{lem:trial}
first chooses a curve, then makes a logarithmic term dominate a
bounded remainder. Both the coefficient of the logarithm and
the bound on the remainder depend on the curve. The proof therefore
gives little control on the number of sites close to the threshold.

There is a separate question about the size of the saving.
Moving one terminal by an angle \(\varepsilon\) at unit radius
and teleporting its share back gives
\[
    0<2-C_{\rm q}(\theta_*-\varepsilon)\le2\sin(\varepsilon/2).
\]
Is there a lower bound \(c\varepsilon^a\) for some \(c,a>0\)?
A small network could realize an arbitrarily small gain, so a bound
on the number of helpers alone would not settle this question.

\section*{AI statement}
OpenAI's GPT-6.3 Astra and GPT-6, Anthropic's Claude Fable 5.2 and
Claude Opus 5.5, and Google's Gemini Carbon assisted with proof
development, exposition and mathematical review. The author takes
full responsibility for all mathematical results and the contents
of this manuscript.

\appendix
\section{A rational enclosure of the angle}\label{app:num}

We give details for reproducing the numerical bound in
Theorem~\ref{thm:angle}. The calculations retain more digits than the main theorem
to separate two nearby rational tests. They use a trial curve and a
dual inequality for \(\mathcal L\). Only the final polynomial tests
use exact arithmetic. No estimate on the accumulated error of a
differential equation solver is needed.

Put
\[
 R_0=10^{26},\qquad q_0=20923933181973152900467828,\qquad
 u(p)=\frac{(R_0^2-p^2,2R_0p)}{R_0^2+p^2}.
\]
For \(u_0=u(p)\) and its reflection \(u_1\), write
\(\Theta(p)=\pi-4\arctan(p/R_0)\).
We certify
\begin{equation}\label{eq:range}
            \Theta(q_0+1)<\theta_*\le\Theta(q_0).
\end{equation}
In degrees, the left endpoint exceeds \(132.72787800\) and the
right is below \(132.72787802\). For example, bound every arctangent
by successive partial sums with 40 and 41 terms, using
\(\pi/4=\arctan(1/2)+\arctan(1/3)\).

\subsection{What to check}

On \(0\le\lambda\le1/2\) use 16 pieces, each with
\(t=(j+z)/16,\ \lambda=t^3/2,\ 0\le z\le1,\ 0\le j<16\).
The instructions below produce degree at most 48 polynomials
\(B,H_0,M\) with two coordinates and three scalar polynomials \(v_i\)
on each piece. Reflect \(B\) in the vertical axis and \(H_0,M\)
in the horizontal axis for the other half, reversing \(\lambda\).
Only \(B,H_0\) must join continuously.

At \(p=q_0+1\) put \(B_1=B,\ B_2=\lambda B,\ B_3=(1-\lambda)B\).
On each piece check \(v_i\ge0\) and
\(v_i^2-|\partial_z B_i|^2\ge0\). Direct summation gives
\[
 2u(q_0+1)\cdot B(0)-
 \sum_{j=0}^{15}\sum_{i=1}^3\int_0^1 v_i(z)\,dz
                  >319\cdot10^{-29}.
\]
The sum bounds \(\mathcal L(B)\) above by reflection. The inverse
change of variable is absolutely continuous, so Lemma~\ref{lem:trial}
applies. This proves the strict side of \eqref{eq:range}.

At \(p=q_0\), check \(H_0(0)=u(q_0)\) and
\begin{equation}\label{eq:checks}
 |M|\le1,\qquad |2(H_0-\lambda H_0')-M|\le1,\qquad
 |2(H_0+(1-\lambda)H_0')-M|\le1.
\end{equation}
Here \(H_0'=8192\,\partial_z H_0/[3(j+z)^2]\). In particular \(|H_0'|\le1\)
almost everywhere. The three negatives of the vectors inside
these norms, in the order first, third, second, can replace
\(P,Q,R\) in the scalar product argument of
\eqref{eq:shoot-support}. Indeed, their weighted sum with weights
\(1,\lambda,1-\lambda\) is \(-2H_0\), and the second minus the
third in this new order is \(-2H_0'\). Therefore
\[
      \mathcal L(B)\ge [-H_0\cdot B]_0^1
              = u_0\cdot B(0)+u_1\cdot B(1)
\]
for every absolutely continuous \(B\). If \(\Theta(q_0)<\theta_*\),
compress the polar angles of the balanced curve about \(\pi/2\)
by the factor \(\Theta(q_0)/\theta_*\). As in the uniqueness
argument in Section~\ref{sec:shoot}, its length functional does
not increase and the endpoint pairing strictly increases. This
contradiction proves the upper bound.

Square the inequalities in \eqref{eq:checks}, clearing the
derivative denominator \(3(j+z)^2\) first in the last two.
For every required nonnegative polynomial \(\sum_{i=0}^d c_i z^i\)
check
\[
             \sum_{i=0}^k c_i\binom{d-i}{k-i}\ge0,\qquad
             0\le k\le d .
\]
These are its Bernstein coefficients multiplied by \(\binom d k\).
All nine tests on each of the 16 pieces pass at the actual
polynomial degrees. Rounding the intermediate series differently
can change the final digits of the trial coefficients. The exact
tests, including the joins and the strict integral inequality,
are sufficient for any such trial.

\subsection{Generating the polynomials}

Here are reproducible instructions to avoid printing the coefficient
tables. Use 70 significant decimal digits, rounding to nearest with
ties to even. Compute formal Taylor series on each piece about
\(t=j/16\) through order 48. Start at
\begin{align*}
 X&=-3.36413624793167485860259936380562176089386402493812375619313,\\
 Y&=2\sqrt{1+X^2},\qquad (U,V,r)=(1,0,1).
\end{align*}
At each later piece take initial values by evaluating the preceding
five polynomials at the right endpoint. Use
\begin{align*}
 m&=1-t^3/2,\quad T=mX+t^2Y/2,\quad W=Y-tX,\\
 a&=\sqrt{1+X^2},\quad b=\sqrt{t^2+Y^2},\quad c=\sqrt{1+T^2},\\
 d&=3/(mW),\qquad f=3W/(c^3+ma^3+b^3/2).
\end{align*}
The recurrences are coefficient comparison in
\[
 \dot X=a^2(d-tfa),\quad t\dot Y=Y+b^2(d-fb),\quad
 (\dot U,\dot V,\dot r)=d(-V,U,rT).
\]
Dots mean derivatives in \(t\). In the rotating frame of
Section~\ref{sec:shoot} these variables represent
\(X=\tau_0,\ Y=t\tau_1,\ W=t(\tau_1-\tau_0)\).
At \(j=0\), to obtain coefficient \(k\ge1\), compute the new
coefficients other than \(Y_k\) first. Set \(Y_k=0\) in the right
side of its equation and divide its coefficient of order \(k\)
by \(k+4\). This accounts for the derivative \(-4\) at the
singular point. At subsequent pieces use ordinary Taylor recursion.

Define \(L(x,y,l)=(Vy-Ux,-Uy-Vx)/l\), and compute to the same order
\[
 A_0=r(U,V),\quad M_0=L(T,1,c),\quad
 R_1=L(X,1,a),\quad Q_2=L(Y,t,b).
\]
Put \(H_1=(M_0+mR_1+(1-m)Q_2)/2\).
Thus \(M_0,Q_2,R_1\) approximate the negatives of the three
unit tangent vectors before rotation. Convert these series to the variable \(z=16t-j\).

\paragraph{Lower trial.}
Rotate \(A_0\) by multiplication by the unit complex number
proportional to \(V(1)+\mathrm i U(1)\), using the final values in
\(t\). This gives \(B\) before rounding. For \(v_i\), use the
negative dot product of \(M_0,Q_2,R_1\), respectively, with the
\(z\)-derivatives of \(A_0,\lambda A_0,mA_0\), respectively,
before rotation. Multiply by the cubic factors before differentiating
and truncate the dot products to degree 48. Add \(10^{-30}\) to each
constant term. Round all coefficients of \(B,v_i\) to multiples
of \(1/D_0\), \(D_0=10^{45}\).

\paragraph{Upper trial.}
Rotate \(H_1,M_0\) together so the initial \(H_1\) points along
\(u=u(q_0)\), obtaining \(\widetilde H,\widetilde M\).
Set \(y=\widetilde H_y(1)\) at the end in \(t\) and
\(\eta=-y/(13u_y/16-y)\). Form
\begin{align*}
 H_0&=(1-\eta)\widetilde H+\eta u(1-t^3/4+t^4/16),\\
 M&=(1-\eta)\widetilde M+\eta u(1-t^4/48).
\end{align*}
In the first piece set the initial three coefficients of \(H_0\)
to \(u,0,0\), and the first two of \(M\) to \(u,0\).
For \(k=2,3\) replace \(M_k\) there by \(Ju\) times
\((Ju)\cdot M_k\) rounded to a multiple of \(1/D_0\), with
\(J\) positive rotation by \(\pi/2\). Round all other coefficients
of these two fields to multiples of
\(1/(D_0(R_0^2+q_0^2))\).

\paragraph{Joins.}
Finally adjust the degree 48 coefficient of each component of
\(B,H_0\) so its value at \(z=1\) equals the next piece's constant
term. On the last piece do this only for the first component of \(B\)
and the second of \(H_0\), setting their final values to zero.
All subsequent checks use these rational coefficients as given.

\begin{thebibliography}{9}
\bibitem{Tele}
C.~H. Bennett, G.~Brassard, C.~Cr\'epeau, R.~Jozsa, A.~Peres and
W.~K. Wootters, Teleporting an unknown quantum state via dual
classical and Einstein--Podolsky--Rosen channels,
Phys. Rev. Lett. \textbf{70} (1993), 1895--1899.

\bibitem{CKR}
G.~C\u{a}linescu, H.~Karloff and Y.~Rabani,
\href{https://doi.org/10.1006/jcss.1999.1687}{An improved approximation
algorithm for multiway cut}, J. Comput. System Sci. \textbf{60}
(2000), 564--574.

\bibitem{IRT}
Makoto Ishihara, Wojciech Roga, and Masahiro Takeoka,
\emph{Fundamental limits of multipartite entanglement and common key
distribution in quantum networks}, \arx{2611.38674v1} (2026).

\bibitem{Nilsson}
Willy Nilsson, \emph{When Bell pairs beat private bits},
\href{https://certxiv.org/abs/certxiv:2612.00075v3}{certXiv:2612.00075v3}
(2026).

\bibitem{QianForest}
Jing Qian, \emph{Heralded GHZ distillation on weighted hypergraphs:
the exact rate--probability--fidelity surface, pure Bell separations
with separated helpers, and conference key equivalence},
\href{https://hexagonmath.org/2612.11702v1}{Hexagon 2612.11702v1}
(2026), \href{https://doi.org/10.5281/zenodo.25773417}{doi:10.5281/zenodo.25773417}.

\bibitem{SE}
Shashank Shekhar and David Elkouss,
\emph{An Entanglement Monotone for GHZ Distillation},
\arx{2611.37558v1} (2026).
\bibitem{Space}
T.~Xiahou, Z.~Li, C.~Wu and J.~Huang,
\href{https://doi.org/10.1109/TIT.2014.2308998}{A geometric perspective
to multiple-unicast network coding}, IEEE Trans. Inform. Theory
\textbf{60} (2014), 2884--2895.
\end{thebibliography}
\end{document}